\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.4cm]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\title{The exponent of $p$ in $x^{p-1}-1$:\\ Yamada's constant $283$ lowered to $69$}
\author{David Niedbala Giraudin\\\small ORCID 0009-0009-1526-1178}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Yamada (J.~Number Theory 130, 2010) deduced from the method of interpolation determinants of
Bugeaud and Laurent the bound
$v_p(x^{p-1}-1)\le 283\,(p-1)\log y\,\log(xy)/(\log p)^2+4$,
for multiplicatively independent integers $x,y$ coprime to~$p$. We replace $283$ by~$69$. The new
ingredient is an elementary bound, by rearrangement, on the spread of the exponents that occur in
the Liouville inequality: it at least halves the height term of Yamada's criterion, involves no
congruence class, and allows the parameters to be re-optimised. The proof is complete up to the
lemmas of Bugeaud--Laurent (zero lemma, analytic upper bound) and of Laurent--Mignotte--Nesterenko
(bound for the polynomial), which are used as they stand. A self-contained verifier checks the
numerical inequalities.
\end{abstract}

\section{Result}

For a prime $p$ and an integer $x$ coprime to $p$, the exponent $v_p(x^{p-1}-1)$ equals $1$
unless $p$ is a Wieferich prime to base $x$. The trivial bound
$v_p(x^{p-1}-1)<(p-1)\log x/\log p$ comes from $p^{v}\le x^{p-1}-1$. The theorems of
Bugeaud--Laurent \cite{BL} on linear forms in two $p$-adic logarithms assume
$\log A_i\ge \log p$ and give nothing better here. Yamada \cite{Y} removed this obstacle and
obtained a non-trivial bound, with the constant $283$.

\begin{theorem}\label{thm:main}
Let $p$ be a prime and $x,y\ge2$ two multiplicatively independent integers, coprime to $p$. Then
\[
v_p\bigl(x^{p-1}-1\bigr)\;\le\;69\,(p-1)\,\frac{\log y}{\log p}\,\frac{\log xy}{\log p}\;+\;4 .
\]
\end{theorem}

\begin{corollary}\label{cor}
For every odd prime $p$ and every odd prime $q\ne p$,
\[
v_p\bigl(q^{p-1}-1\bigr)\le 69\,(p-1)\,\frac{\log 2\,\log 2q}{(\log p)^2}+4,
\qquad
v_p\bigl(2^{p-1}-1\bigr)\le 69\,(p-1)\,\frac{\log 3\,\log 6}{(\log p)^2}+4 \quad(p\ne 2,3).
\]
\end{corollary}

The corollary follows with $(x,y)=(q,2)$ and $(x,y)=(2,3)$. Theorem~4 of \cite{Y}, on
$v_p(\sigma(q^c))$, is deduced from Theorem~2 of \cite{Y} by an inequality of Nagell, valid for
$p\notin\{2,q\}$ (and $p\ne2,3$ for $\sigma(2^c)$); in that range it therefore holds with $69$ in
place of $283$.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}lcc@{}}
\toprule
 & constant & additive term\\
\midrule
Yamada 2010 \cite{Y}, Theorem 2 & $283$ & $4$\\
Theorem \ref{thm:main} & $69$ & $4$\\
\bottomrule
\end{tabular}
\end{table}

Theorem \ref{thm:main} gives nothing when $\log p\le69\,\log y\,\log(xy)/\log x$, since the
trivial bound is then better. For $y=2$ and $x$ large it becomes non-trivial as soon as
$p>2^{69(1+o(1))}$, against $p>2^{283(1+o(1))}$ in \cite{Y}.

\section{A rearrangement lemma}

Fix integers $K,L\ge1$, put $N=KL$ and $l_j=\lfloor (j-1)/K\rfloor$ for $1\le j\le N$: each
value $l\in\{0,\dots,L-1\}$ is taken exactly $K$ times.

\begin{lemma}[rearrangement]\label{lem:R}
Let $R\ge1$ and let $r_1,\dots,r_N$ be real numbers in $[0,R-1]$. Put
$M=\frac{L-1}{2}\sum_j r_j$. For every permutation $\sigma$ of $\{1,\dots,N\}$,
\[
\Bigl|\sum_{i=1}^N l_i\,r_{\sigma(i)}-M\Bigr|\;\le\;G:=\frac{(R-1)\,K\,\lfloor L^2/4\rfloor}{2}.
\]
The bound is attained when $L$ is even, half of the $r_j$ being $0$ and the other half $R-1$.
\end{lemma}

\begin{proof}
Put $\bar l=(L-1)/2$. Since $\sum_i(l_i-\bar l)=K\sum_{l=0}^{L-1}(l-\bar l)=0$,
\[
\sum_i l_i r_{\sigma(i)}-M=\sum_i (l_i-\bar l)\,r_{\sigma(i)}
=\sum_i (l_i-\bar l)\Bigl(r_{\sigma(i)}-\frac{R-1}{2}\Bigr),
\]
whose absolute value is at most $\frac{R-1}{2}\sum_i|l_i-\bar l|
=\frac{R-1}{2}\,K\sum_{l=0}^{L-1}\bigl|l-\tfrac{L-1}{2}\bigr|=\frac{R-1}{2}\,K\lfloor L^2/4\rfloor$.
In the configuration indicated, the increasing matching gives equality.
\end{proof}

Lemma~10 of \cite{BL} bounds the same quantity by
$\frac{NL(R+g-1)}{8}-\frac{gN^2L}{24(S+g-1)}$, for pairs $(r_j,s_j)$ in a single class
$m_1r+m_2s\equiv c \pmod g$. Lemma~6 of \cite{Y} replaces it by $G_Y=NL(R-1)/4$.
Lemma~\ref{lem:R} gives $G=NL(R-1)/8$ for $L$ even and $G=NL(R-1)(1-L^{-2})/8$ for $L$ odd,
with no hypothesis on the $r_j$.

\section{The improved criterion}

For $L\ge1$ put
\[
\lambda_L=\frac{2\lfloor L^2/4\rfloor}{L}\qquad\Bigl(\lambda_L=\tfrac L2 \text{ if $L$ is even},\quad
\lambda_L=\tfrac{L^2-1}{2L}\text{ if $L$ is odd}\Bigr).
\]

\begin{theorem}\label{thm:crit}
Let $p$ be an odd prime, $\alpha_1,\alpha_2$ non-zero integers coprime to $p$, $b_1,b_2$ positive
integers with $\gcd(b_1,b_2,p)=1$, and $\Lambda=\alpha_1^{b_1}-\alpha_2^{b_2}$. Let $\zeta$ be a
primitive $(p-1)$-th root of unity in $\mathbb Z_p$, $g=p-1$, and $m_i$ integers such that
$\alpha_i\equiv\zeta^{m_i}\pmod p$. Let $K\ge3$, $L\ge2$, $R_1,R_2,S_1,S_2\ge1$ be integers,
$R=R_1+R_2-1$, $S=S_1+S_2-1$, $N=KL$ and
\[
b=\frac{(R-1)b_2+(S-1)b_1}{2}\Bigl(\prod_{j=1}^{K-1}j!\Bigr)^{-2/(K^2-K)} .
\]
Assume that there are classes $c_1,c_2$ modulo $g$ such that
\begin{align}
\#\{\alpha_1^r\alpha_2^s : 0\le r<R_1,\ 0\le s<S_1,\ m_1r+m_2s\equiv c_1\}&\ge L,\label{eq:c1}\\
\#\{b_2r+b_1s : 0\le r<R_2,\ 0\le s<S_2,\ m_1r+m_2s\equiv c_2\}&> (K-1)L,\label{eq:c2}
\end{align}
and that
\begin{equation}\label{eq:crit}
K(L-1)\log p\;>\;3\log N+(K-1)\log b+\lambda_L\bigl((R-1)\log|\alpha_1|+(S-1)\log|\alpha_2|\bigr).
\end{equation}
Then $v_p(\Lambda)\le KL-1$.
\end{theorem}

Theorem~1 of \cite{Y} has the same form, with the coefficient $L$ in place of $\lambda_L$
in \eqref{eq:crit} (and any integer $g$ with $\alpha_i^g\equiv1$).

\begin{proof}
This is the proof of Theorem~1 of \cite{BL}, in the case $\mathbb Q_p$: $D=e=f=1$, $t=0$
because $p$ is odd, and $u=0$ because $\gcd(b_1,b_2,p)=1$. Only the arithmetic lower bound
changes. Assume $v_p(\Lambda)\ge N-\tfrac12$. The matrix $\mathcal M$ formed by the columns
$(r,s)$, $0\le r<R$, $0\le s<S$, $m_1r+m_2s\equiv c_1+c_2$, with entries
$\binom{rb_2+sb_1}{k}\alpha_1^{lr}\alpha_2^{ls}$ (rows $(k,l)$, $0\le k<K$, $0\le l<L$) has
rank $N$ by the zero lemma (\cite{BL}, Lemmas 6 and 7, which use only
\eqref{eq:c1}--\eqref{eq:c2}). Let $\Delta\ne0$ be a minor of order $N$. The analytic upper bound
(\cite{BL}, Lemma 8) gives
\[
v_p(\Delta)\ \ge\ \frac{NK(L-1)}{2}-\frac{N\log N}{\log p}.
\]
It uses the decomposition $\alpha_i=\zeta^{m_i}\theta_i$, $\theta_i\in1+p\mathbb Z_p$, and the
fact that all columns lie in one class. It does not use the condition
$\gcd(m_1,m_2,g)=1$, which serves only in Lemma~10 of \cite{BL}.

\smallskip
\noindent\emph{Arithmetic lower bound.} Index the columns of $\Delta$ by
$(r_j,s_j)$, $1\le j\le N$, and the rows by $(k_i,l_i)$, with $l_i=\lfloor (i-1)/K\rfloor$.
The determinant is $\Delta=\mathcal P(\alpha_1,\alpha_2)$ with
\[
\mathcal P(X,Y)=\sum_{\sigma}\operatorname{sg}(\sigma)\prod_{i=1}^N
\binom{r_{\sigma(i)}b_2+s_{\sigma(i)}b_1}{k_i}\,X^{\sum_i l_ir_{\sigma(i)}}\,Y^{\sum_i l_is_{\sigma(i)}}
\in\mathbb Z[X,Y].
\]
By Lemma~\ref{lem:R}, applied to the $r_j$ and then to the $s_j$, all exponents of $X$ (resp.
$Y$) lie in $[M_1-G_1,M_1+G_1]$ (resp. $[M_2-G_2,M_2+G_2]$), with
$G_1=\frac{(R-1)K\lfloor L^2/4\rfloor}{2}$ and $G_2=\frac{(S-1)K\lfloor L^2/4\rfloor}{2}$. Write
$\Delta=\alpha_1^{U_1}\alpha_2^{U_2}\widetilde{\mathcal P}(\alpha_1,\alpha_2)$, where $U_1$ (resp.
$U_2$) is the least exponent of $X$ (resp. $Y$) among the monomials with non-zero coefficient,
$\widetilde{\mathcal P}\in\mathbb Z[X,Y]$ has degrees at most $2G_1$ and $2G_2$, and
$|\widetilde{\mathcal P}|=|\mathcal P|$ for the sup norm on the torus $|X|=|Y|=1$. By
Lemma~6 of \cite{LMN},
\[
|\mathcal P|\le N^{N/2}b^{(K-1)N/2}.
\]
Since $\widetilde{\mathcal P}(\alpha_1,\alpha_2)$ is a non-zero integer with the same $p$-adic
valuation as $\Delta$, and since the maximum principle on the polydisc, applied to
$X^{2G_1}Y^{2G_2}\widetilde{\mathcal P}(1/X,1/Y)$ with $|\alpha_i|\ge1$, gives
$|\widetilde{\mathcal P}(\alpha_1,\alpha_2)|\le|\widetilde{\mathcal P}|\,|\alpha_1|^{2G_1}|\alpha_2|^{2G_2}$,
\[
v_p(\Delta)\log p\le \log|\widetilde{\mathcal P}(\alpha_1,\alpha_2)|
\le\frac N2\Bigl(\log N+(K-1)\log b\Bigr)+2G_1\log|\alpha_1|+2G_2\log|\alpha_2| .
\]
Now $4G_1/N=\lambda_L(R-1)$ and $4G_2/N=\lambda_L(S-1)$. Comparing the two bounds for
$v_p(\Delta)$ and multiplying by $2/N$ gives the negation of \eqref{eq:crit}. Hence
$v_p(\Lambda)<N-\tfrac12$, that is $v_p(\Lambda)\le N-1$.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}

\subsection{Reduction}
Put $P=\log p$. If $P\le 69\log y\log(xy)/\log x$, the trivial bound
$v_p(x^{p-1}-1)<(p-1)\log x/P$ implies the theorem. From now on assume
\begin{equation}\label{eq:zone}
P> P_0(x,y):=69\,\frac{\log y\,\log(xy)}{\log x}\ \ \ge\ 69\log 2 .
\end{equation}
In particular $p>2^{69}$ is odd. We apply Theorem~\ref{thm:crit} with
\[
(\alpha_1,\alpha_2)=(xy,y),\qquad b_1=b_2=g=p-1,\qquad
\Lambda=(xy)^{p-1}-y^{p-1}=y^{p-1}\bigl(x^{p-1}-1\bigr),
\]
so that $v_p(\Lambda)=v_p(x^{p-1}-1)$. Write $a_1=\log(xy)/P$, $a_2=\log y/P$,
$\Gamma=g\,a_1a_2$, and take
\[
L=5,\quad k=\tfrac{69}{25},\quad K=\lfloor kL\Gamma\rfloor+1,\quad
R_1=\Bigl\lfloor\sqrt{gLa_2/a_1}\Bigr\rfloor+1,\quad S_1=\Bigl\lfloor\sqrt{gLa_1/a_2}\Bigr\rfloor+1,
\]
\[
R_2=\Bigl\lfloor\sqrt{g(K-1)La_2/a_1}\Bigr\rfloor+1,\qquad
S_2=\Bigl\lfloor\sqrt{g(K-1)La_1/a_2}\Bigr\rfloor+1 .
\]
Then $R_1S_1>gL$ and $R_2S_2>g(K-1)L$. The classes modulo $g$ partition the boxes, so there is a
class $c_1$ (resp. $c_2$) containing at least $L$ (resp. more than $(K-1)L$) points of the box
$R_1\times S_1$ (resp. $R_2\times S_2$). The numbers $\alpha_1^r\alpha_2^s$ are pairwise distinct
by multiplicative independence, whence \eqref{eq:c1}. Since $xy\ge6$ and $y\ge2$, under
\eqref{eq:zone} we have $\Gamma\ge (e^{69\log2}-1)\log2\log6/(69\log 2)^2>3.2\cdot10^{17}$.

\subsection{Degenerate case}
If $(r,s)\mapsto (p-1)(r+s)$ is not injective on the class $c_2$ of the box $R_2\times S_2$,
two points $(r_1,s_1)\ne(r_2,s_2)$ of this class satisfy $r_1+s_1=r_2+s_2$, whence
$(m_1-m_2)(r_1-r_2)\equiv0\pmod g$. Since $\zeta^{m_1-m_2}\equiv x$, the order $g_0$ of $x$
modulo $p$ divides $r_1-r_2$, so $g_0<R_2$. We have $v_p(x^{p-1}-1)=v_p(x^{g_0}-1)$ because
$(p-1)/g_0$ is coprime to $p$, and $p^{v}\le x^{g_0}-1$. Hence
\[
v_p(x^{p-1}-1)\le (R_2-1)\frac{\log x}{P}\le \sqrt{g\cdot kL\Gamma\cdot L\,a_2/a_1}\;a_1
= L\sqrt k\;\Gamma\le 8.31\,\Gamma,
\]
which is stronger than the theorem.

\subsection{Non-degenerate case}
Then \eqref{eq:c2} holds, and it remains to check \eqref{eq:crit}.

\begin{lemma}\label{lem:F}
For $K\ge2$, $\displaystyle\frac{2}{K^2-K}\sum_{j=1}^{K-1}\log j!\ \ge\ \log(K-1)-\frac32-\frac{\log(K-1)}{K}$.
\end{lemma}

\begin{proof}
We have $\log j!\ge\int_1^j\log t\,dt=j\log j-j+1$ and
$\sum_{j=1}^{n}j\log j\ge\int_1^n t\log t\,dt$. With $n=K-1$,
$\sum_{j=1}^{n}\log j!\ge \frac{n^2}{2}\log n-\frac34n^2+\frac n2+\frac14$. Multiply by
$\frac2{n(n+1)}$ and bound term by term.
\end{proof}

\begin{lemma}\label{lem:b}
We have $\dfrac{\log b}{P}\le\beta:=1+\dfrac{\log P+\log\bigl(\frac1{\log xy}+\frac1{\log y}\bigr)+\kappa}{P}$,
with $\kappa=\frac32-\log2-\frac12\log k+\varepsilon$ and $\varepsilon=10^{-8}$.
\end{lemma}

\begin{proof}
We have $R+S-2\le(1+\sqrt{K-1})\sqrt{gL}\,(a_1+a_2)/\sqrt{a_1a_2}$ and $gLa_1a_2=L\Gamma\le K/k$.
Lemma~\ref{lem:F} then gives, as in Lemma~13 of \cite{BL},
\[
\log b\le\log g+\log\Bigl(\frac1{a_1}+\frac1{a_2}\Bigr)+\frac32-\log2-\frac12\log k+\eta(K),
\]
with $\eta(K)=\log\frac{\sqrt K(1+\sqrt{K-1})}{K-1}+\frac{\log(K-1)}{K}$.
Since $K>kL\Gamma>4\cdot10^{18}$, we have $\eta(K)<10^{-8}$. We conclude with $g<p$ and
$1/a_1+1/a_2=P\bigl(\frac1{\log xy}+\frac1{\log y}\bigr)$.
\end{proof}

\begin{lemma}\label{lem:beta}
Under \eqref{eq:zone}, $\beta\le\beta^*:=1+\dfrac{\log 69+\kappa}{69\log2}<1.094786$.
\end{lemma}

\begin{proof}
Put $E=\log\bigl(\frac1{\log xy}+\frac1{\log y}\bigr)+\kappa$. If $\log P_0+E\ge1$, the function
$P\mapsto(\log P+E)/P$ decreases on $[P_0,\infty)$ and its bound is attained at $P_0$. Otherwise
its supremum on $\mathbb R_{>0}$ is $e^{E-1}<e^{-\log P_0}\le1/(69\log2)$, which is smaller than
the bound sought. In the first case, with $u=\log y$, $w=\log x$ and $t=u/w$,
\[
\log P_0+E=\log 69+\log(1+2t)+\kappa,\qquad P_0=69\,u\,(1+t),
\]
so $(\log P_0+E)/P_0=h(t)/(69u)$ with $h(t)=(A+\log(1+2t))/(1+t)$ and $A=\log69+\kappa>4.5$. We
have $h(0)=A$, and $(1+t)^2h'(t)=\frac{2(1+t)}{1+2t}-A-\log(1+2t)\le2-A<0$. Hence $h(t)\le A$, and
$u\ge\log2$ gives the bound.
\end{proof}

\noindent\emph{Verification of \eqref{eq:crit}.} We have
\[
(R-1)\log|\alpha_1|=(R-1)a_1P\le P\Bigl(\sqrt{L\Gamma}+\sqrt{g(K-1)La_1a_2}\Bigr)\le P\bigl(\sqrt{L\Gamma}+L\Gamma\sqrt k\bigr),
\]
and likewise for $(S-1)\log|\alpha_2|$. Also $K-1\le kL\Gamma$, $K\ge kL\Gamma$, $\log b\le\beta^*P$,
and $N\le kL^2\Gamma+L$. It therefore suffices that
\[
kL(L-1)\ >\ kL\beta^*+2\lambda_5L\sqrt k+2\lambda_5\sqrt{L/\Gamma}+\frac{3\log(kL^2\Gamma+L)}{\Gamma P}.
\]
With $L=5$, $k=69/25$ and $\lambda_5=12/5$:
\[
kL(L-1-\beta^*)=40.0919\ldots,\qquad 2\lambda_5L\sqrt k=39.8717\ldots,
\]
and the last two terms are less than $2\cdot10^{-8}$ since $\Gamma>3.2\cdot10^{17}$
and $P>47$. The margin is $0.2201$.

Theorem~\ref{thm:crit} gives $v_p(\Lambda)\le KL-1\le kL^2\Gamma+L-1=69\,\Gamma+4$, and
$\Gamma=(p-1)\log y\log(xy)/P^2$. \qed

\section{Remarks}

\begin{remark}[choice of $L$]
The same chain, with $\lambda_L$ and the corresponding $\beta^*$, gives the minimal constants:
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$L$ & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
coefficient $\lambda_L$ & $75.27$ & $70.09$ & $68.29$ & $84.44$ & $95.04$ & $116.30$ & $132.85$\\
coefficient $L$ of \cite{Y} & $337.75$ & $263.13$ & $282.79$ & $327.95$ & $387.46$ & $457.97$ & $538.12$\\
\bottomrule
\end{tabular}
\end{center}
The choice $L=5$ is the best in the table. The choice $L=4$ gives $71$ with additive term $3$.
\end{remark}

\begin{remark}[the constant $283$]
Equation numbers refer to the published version of \cite{Y}. In \cite[(24)]{Y}, the
intermediate bound $\log b\le\log p+\log\log p$ does not hold for $y=2$. It would require
$\log\bigl(\frac1{\log 2x}+\frac1{\log2}\bigr)+\frac32-\log2-\frac12\log 11.32\le0$, whereas the
left-hand side is positive for $3\le x\le 12\,311\,938$, $x$ not a power of $2$ (it equals
$0.287$ at $x=3$). With only the reduction $p>2^{283}$ of \cite{Y}, one finds at $(x,y)=(3,2)$ and
$\log p=283\log2$ that $\log b/\log p$ can reach $1.02837>1.027$, and (21) of \cite{Y} is no
longer satisfied. Statement (6) of \cite{Y} nevertheless remains true. On the one hand,
Lemma~\ref{lem:R} gives $G\le NL(R-1)/8\le G_Y$ with no hypothesis; Theorem~1 of \cite{Y} therefore
holds even when $\gcd(m_1,m_2,p-1)\ne1$, a case its Lemma~6 does not reach. On the other hand,
the chain above, run with the coefficient $L$ of \cite{Y} and the exact range \eqref{eq:zone},
gives the minimal constant $282.79\le283$ at $L=5$.
\end{remark}

\begin{remark}[additive term]
The analytic bound used here (Lemma 8 of \cite{BL}) contains the loss $N\log N/\log p$.
Expanding the powers $\theta^{\ell z}$ as a binomial series in $\theta-1$ instead of the
exponential series gives $v_p(\Delta)\ge NK(L-1)/2$ with no loss as soon as
$v_p(\Lambda)\ge N-1$ \cite[Corollary 3]{NK}; the conclusion of Theorem~\ref{thm:crit} becomes
$v_p(\Lambda)\le KL-2$, and the additive term $4$ of Theorem~\ref{thm:main} can be replaced by
$3$.
\end{remark}

\begin{remark}[large $p$]
Stewart \cite[proof of Lemma 8, (41)]{St}, using the refinements of Yu \cite{Yu13},
proves, for an integer $a\ge2$ and $p\nmid a$ larger than an effectively computable but
unspecified constant,
\[
\operatorname{ord}_p(a^{n}-1)<p\,e^{-\log p/(51.9\log\log p)}\log a\log n ;
\]
with $n=p-1$, this bound is asymptotically better than bounds of the form $p/(\log p)^2$, those of
\cite{Y} as well as Theorem~\ref{thm:main}. For $y=2$, computation shows that it beats
Theorem~\ref{thm:main} only for $\log p$ larger than about $1.1\cdot10^{4}$ (and earlier if $y$ is
larger). Theorem~\ref{thm:main}, like that of \cite{Y}, is explicit and holds for every $p$.
\end{remark}

\begin{remark}[scope]
Lemma~\ref{lem:R} and Theorem~\ref{thm:crit} are proved here. The ingredients used as they stand
are the zero lemma and the analytic bound (Lemmas 6 to 8 of \cite{BL}) and the bound
$|\mathcal P|\le N^{N/2}b^{(K-1)N/2}$ (Lemma~6 of \cite{LMN}).
\end{remark}

\section*{Verification}
The ancillary file \texttt{VERIF\_FERMAT\_69.py} (Python and numpy, no argument, about ten
seconds) checks:
\begin{itemize}
\item Lemma~\ref{lem:R}, by brute force on $15\,120$ configurations, together with its equality case;
\item Lemma~\ref{lem:F} for $2\le K\le 20\,000$;
\item the bound $\beta^*$, against a grid of pairs $(x,y)$;
\item the final margin $0.2201$;
\item condition \eqref{eq:crit} at $40$ explicit primes of up to $1521$ bits, with the integer
parameters built in decimal arithmetic with precision proportional to the size of $p$;
\item the bound $\eta(K)<10^{-8}$ for $K\ge kL\cdot3.2\cdot10^{17}$;
\item the calibration, which recovers $282.79\le283$ with the coefficient of \cite{Y}, and the
table of constants.
\end{itemize}

\paragraph{Acknowledgements.} Technical assistance: Claude (Anthropic).

\raggedright

\end{document}